\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Moments of gaps between squarefree numbers in Lean 4},pdfauthor={Xiru An}}
\newcommand{\src}[2]{\href{https://github.com/dawncx0825/jsp-000146-lean/blob/1d8dfeb93fc4b2135e1076cdbef748bf826623bb/#1}{\texttt{#2}}}
\newcommand{\rad}{\operatorname{rad}}
\title{Moments of gaps between squarefree numbers in Lean 4}
\author{Xiru An}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We describe a Lean 4 formalization of the limiting gap moment in
Erd\H{o}s problem 145 for every nonnegative real exponent.
A radical estimate limits how often large prime squares divide
integers in a short block. Double counting the remaining prime squares
gives a tail bound uniform in the averaging cutoff. We explain the
passage from this bound to the real-exponent statement and identify
the proof declarations, reused results and reproduction commands.
\end{abstract}

\section{Statement and scope}
Write $s_0<s_1<\cdots$ for the positive squarefree integers, with
$s_0=1$. Put $g_n=s_{n+1}-s_n$ and $A(x)=\{n\ge0:s_n\le x\}$.
The declaration \src{Erdos145/Main.lean}{Erdos145.erdos\_145}
proves the following assertion of Formal Conjectures~\cite{fc}.
For every $\alpha\in\mathbb R$ with $\alpha\ge0$ there is a
$\beta\in\mathbb R$ such that
\[
 \lim_{x\to+\infty}\frac{1}{x}\sum_{n\in A(x)}g_n^\alpha=\beta.
\]
The cutoff $x$ is real. The last gap counts even when its right
endpoint exceeds $x$. The averaging denominator is $x$, so at
$\alpha=0$ the expression is the proportion $|A(x)|/x$.

The formalization extends the Cauchy argument in Yoo's development
for $0\le\alpha\le2$~\cite{yoo}. The purpose of this note is to
explain the formal proof and its dependencies. We make no claim of
priority for the mathematical result or its formalization~\cite{record}.

\section{The uniform tail}
For each fixed integer $k\ge0$ the key statement
\src{Erdos145/Tail.lean}{Erdos145Tail.\allowbreak uniform\_power\_tail}
says that for each $\varepsilon>0$ there are $D\in\mathbb N$ and
$X_0\in\mathbb R$, both at least one, such that
\begin{equation}\label{eq:tail}
 x\ge X_0\quad\Longrightarrow\quad
 \frac1x\sum_{\substack{n\in A(x)\\g_n\ge D}} g_n^k
 \le\varepsilon .
\end{equation}
We outline how the formalization obtains the two uniform cutoffs.
Fix
\[
 J=k+2,\qquad \delta=\frac1{4(2k+3)},\qquad
 R=8(2k+3),\qquad L=64R,\qquad Z=x^\delta .
\]

\paragraph{Large prime squares.}
For $F_L(m)=\prod_{j=0}^{L-1}(m+j)$,
\src{JSP777/Bound.lean}{Consecutive.bound} gives, for large $m$,
\[
 (L-\tfrac32)\log m\le \log\rad F_L(m)+O_L(1).
\]
Here $\rad$ denotes the product of distinct prime factors.
This is Liu's specialization of the linear-forms development in the
OpenAI library~\cite{liu,oai}. To see its use in
\src{Erdos145/Block.lean}{block\_bound}, suppose $1\le m\le3x$ and
$R+1$ positions in the block have prime-square divisors $p_j^2$
with $p_j>Z$. For large $x$, $Z>L$, so these primes are distinct.
Their product times $\rad F_L(m)$ divides $F_L(m)$. For $m\ge L$
we have $F_L(m)\le(2m)^L$. Combining the bounds gives
\[
 (R+1)\delta\log x\le\tfrac32\log(3x)+O_L(1),
\]
which fails for large $x$ since $R\delta=2$. The bounded values of
$m$ below the two thresholds have no such divisors once $x$ is large.

\paragraph{Positions in a gap.}
Let $K=g_n-1\ge L$ with $n\in A(x)$. The estimate
$s_{n+1}\le 2s_n$~\cite{yoo} puts the interior positions below $2x$.
Each is divisible by some prime square. By the reciprocal-square
bound in \src{Erdos145/MidCount.lean}{MidCount.lean}, primes
$p\le K/16$ cover at most $(11/18+1/16)K$ positions. Splitting the
interval into blocks of length $L$, extending the last if necessary,
shows that primes $p>Z$ cover at most
$R\lceil K/L\rceil\le K/32$ positions. Thus at least $K/4$
positions $h$ satisfy
\[
 1\le h\le K,\qquad p^2\mid s_n+h,\qquad K/16<p\le Z
\]
for some prime $p$. In particular $K<16Z$.

\paragraph{Counting the gaps.}
Take $T=2^i\ge\max(2048,8J,L)$, and write $N_T$ for the number of
$n\in A(x)$ with $T\le g_n-1<2T$. The lemma
\src{Erdos145/CountDyadic.lean}{count\_dyadic} gives
\[
 N_T\le J!(8/T)^J\bigl(x\,64^J+(2TZ)^J\bigr).
\]
Indeed, select one admissible prime per good position. Within a gap
the primes are distinct since $p^2>(T/16)^2>2T$.
There are at least $(T/8)^J/J!$ choices of $J$ pairs $(h,p)$.
Each choice fixes $s_n$ modulo the product of the $p^2$ by the
Chinese remainder theorem. The number of eligible starts is at most
$x\prod p^{-2}+1$. To sum this upper bound over the choices, use
$2T\sum_{p>T/16}p^{-2}\le64$ and at most $2TZ$ possible pairs.

Since $g_n\le2T$, the contribution of this level to the unnormalized
sum is $O_k(x\,4^{-i}+T^k Z^J)$. Nonempty levels have $T<16Z$.
Even the crude bound $O(Z)$ on their number suffices. Summing over
$i\ge i_0$ and dividing by $x$ yields
\[
 O_k(4^{-i_0})+O_k(Z^{2k+3}/x)
 =O_k(4^{-i_0})+O_k(x^{-3/4}).
\]
First choose $i_0$ sufficiently large and set $D=2^{i_0}+1$.
Then take $X_0$ large enough for the block estimate and the second
error term. This proves~\eqref{eq:tail}.

\section{Passage to real exponents}
For $k=\lceil\alpha\rceil$ we have $g_n^\alpha\le g_n^k$.
With $D$ fixed, the truncated average is a finite sum of
$d^\alpha$ times
$x^{-1}\#\{n\in A(x):g_n=d\}$ for $1\le d<D$.
Each density converges by the imported fixed-gap theorem~\cite{yoo}.
The difference between two sufficiently late averages is therefore
bounded by the difference for the truncated sums plus two tails
from~\eqref{eq:tail}. The Cauchy criterion gives a finite real
limit. No formula for $\beta$ is required.

\section{Reproduction and provenance}
Use Lean 4.34.1 with the committed Lake manifest. From a fresh
checkout of the \href{https://github.com/dawncx0825/jsp-000146-lean}{public repository},
run the following commands.
\begin{small}
\begin{verbatim}
git checkout 1d8dfeb93fc4b2135e1076cdbef748bf826623bb
lake exe cache get
lake build Erdos145
lake env lean Verify145.lean
\end{verbatim}
\end{small}
The file \src{Verify145.lean}{Verify145.lean} repeats the definitions
and target in a fresh namespace. It obtains
\texttt{Erdos145Check.erdos\_145} directly from the main declaration.
The documented axiom output for both declarations lists
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
This check concerns the formal statements. It supplies no independent
human review of this exposition.

\paragraph{Contributions and AI assistance.}
Xiru An contributed the Lean development of the block estimate,
counting argument, tail bound and final assembly with assistance
from Claude (Anthropic)~\cite{record}. The project
\src{NOTICE}{NOTICE} records the Apache 2.0 sources, including
the original definitions and the adaptations of Yoo's code.
OpenAI Codex drafted this note from the public sources and proof
description. The pinned code and its original acknowledgments
remain available with the project.

\end{document}